\documentclass[11pt,a4paper]{article}
\usepackage[margin=25.4mm,top=25mm,bottom=26mm,headheight=15pt,headsep=7mm,footskip=12mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amsthm,mathtools}
\usepackage{newtxtext,newtxmath,microtype}
\usepackage{booktabs,array,enumitem,xcolor,fancyhdr,titlesec}
\definecolor{navy}{HTML}{1B4378}
\definecolor{muted}{HTML}{444B55}
\definecolor{rulegray}{HTML}{BDC9D4}
\usepackage[colorlinks=true,linkcolor=navy,citecolor=navy,urlcolor=navy,bookmarksnumbered=true,pdfauthor={Henry He},pdftitle={First zeros of binary rumor sequences through initial layer 274,877,906,925}]{hyperref}
\usepackage{bookmark}
\titleformat{\section}{\normalfont\large\bfseries}{\thesection.}{0.6em}{}
\titleformat{\subsection}{\normalfont\normalsize\bfseries}{\thesubsection.}{0.55em}{}
\titlespacing*{\section}{0pt}{14pt plus 3pt minus 2pt}{6pt plus 1pt}
\titlespacing*{\subsection}{0pt}{10pt plus 2pt minus 1pt}{4pt plus 1pt}
\setlist{leftmargin=1.7em,topsep=4pt,itemsep=2.5pt,parsep=0pt}
\newtheorem{prop}{Proposition}[section]
\newtheorem{lem}[prop]{Lemma}
\theoremstyle{definition}
\newtheorem{result}[prop]{Computational result}
\newcommand{\file}[1]{{\small\nolinkurl{#1}}}
\newcommand{\DT}{\mathcal D}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries First zeros of binary rumor sequences\\[3pt]
through initial layer 274,877,906,925\par}
\vspace{10pt}
{\large Henry He\par}
\vspace{3pt}
{\small Beijing Institute of Technology\enspace$\cdot$\enspace
\href{https://orcid.org/0009-0002-4021-070X}{ORCID 0009-0002-4021-070X}\enspace$\cdot$\enspace Preprint v1\enspace$\cdot$\enspace\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}\par}
\end{center}
\begin{abstract}
For the binary running-modulus recursion $z_m=2z_{m-1}\bmod m$, we compute
the maximum absolute first-zero layer over all integer starts
$1\le r\le t\le 274\,877\,906\,925$. It is $2\,071\,605\,984\,630$.
Every earlier first zero in this family occurs by layer $969\,355\,365\,422$.
The calculation propagates sets of distances to a reflected pair of boundaries.
A product of two small sets of weighted binary sums initializes the propagation.
Once all distances agree, one ordinary trajectory determines the last surviving
direction. We give an attaining unit start, a table for 125 consecutive terms of
OEIS A177356 and four further terms that share a later first zero.
The conclusion is finite. The universal termination conjecture remains open.
\end{abstract}

\section{A maximum over all starts}
Dearden and Metzger~\cite{dm} study recursions in which the modulus grows by one
at each step. In the binary case, fix integers $t\ge1$ and $1\le r\le t$ and set
\begin{equation}\label{eq:rec}
 z_t=r,\qquad z_m=2z_{m-1}\bmod m,\qquad 0\le z_m<m\quad(m>t).
\end{equation}
Write $D(t,r)=\min\{m>t:z_m=0\}$, taking the minimum of the empty set to be
infinite. The waiting time $a(t)=D(t,1)-t$ is the unit-start sequence
A177356~\cite{oeis}. For example, $(t,r)=(15,1)$ gives
$1,2,4,8,16,12,3,6,12,0$, so $D(15,1)=24$ and $a(15)=9$.
The distinction between a layer and a waiting time matters when starts vary.

Put $P=2^{38}$ and define
\[
 T=P-20=274\,877\,906\,924,\quad V=969\,355\,365\,422,\quad Z=2\,071\,605\,984\,630.
\]
\begin{result}\label{res:main}
For the entire triangular set of starts $1\le r\le t\le T+1$,
\[
 \max_{1\le r\le t\le T+1}D(t,r)=Z,\qquad
 D(t,r)\in[2,V]\cup\{Z\}.
\]
The start $(T-33,1)$ attains the maximum. In particular,
$a(274\,877\,906\,891)=1\,796\,728\,077\,739$.
\end{result}

It suffices to process the single layer $T$. Each earlier start still positive
at $T$ has a legal value there. Conversely, every $r$ at $T$ is included in the
family. Since $T+1$ is odd, doubling modulo $T+1$ permutes $1,\ldots,T$.
The extra start $r=T+1$ at that layer and the already represented value
$T/2$ both map to $T$ at layer $T+2$.

This reduction leaves more than $274$ billion starts on one row.
The useful symmetry exchanges a state and its reflection about the center
of the row. The two images can experience different first zeros. We retain
only their common distance during the large set calculation, then use the
ordinary recurrence to resolve the ambiguity.

The proof of the computational result uses two numerical inputs. Section~\ref{sec:sets}
gives the evolution of one complete set of folded states. Section~\ref{sec:witness}
traces one ordinary trajectory past synchronization. We separate the deductions
from these inputs so that the scope of each computation can be checked.

\clearpage
\section{A quotient by reflection}\label{sec:fold}
We use the reflection underlying the folding reduction of~\cite{he}.
An auxiliary positive representative at layer $m$ lies in $[1,m+1]$ and obeys
\begin{equation}\label{eq:rep}
 2v_{m-1}=v_m+m b_m,\qquad b_m\in\{0,1\}.
\end{equation}
For ordinary residues we can follow~\eqref{eq:rec} until the first zero. At equality
$2v_{m-1}=m$ we can continue with $v_m=m$. The ordinary zero remains absorbing.
The auxiliary recurrence admits both $1$ and $m+1$ when $2v_{m-1}=m+1$.

\begin{lem}\label{lem:fold}
Writing $d_m=\min(v_m,m+2-v_m)$ gives the deterministic update
\begin{equation}\label{eq:fold}
 d_m=\min(2d_{m-1},\,m+2-2d_{m-1}).
\end{equation}
For $m>T$, any positive ordinary state arising from layer $T$ has one of the
two values $d_m$ and $m+2-d_m$ associated to its folded trajectory.
\end{lem}
\begin{proof}
Replacing every $v_i$ by $i+2-v_i$ replaces each bit $b_i$ by $1-b_i$ in
\eqref{eq:rep}. We can thus take the preceding representative to be
$d_{m-1}\le (m+1)/2$. If $2d_{m-1}\le m$, the positive output is
$2d_{m-1}$. In the remaining case both outputs fold to 1.
A positive ordinary state has had no earlier zero, so its ordinary history
itself supplies the required positive representatives.
\end{proof}

Let $\DT_m$ denote the image at $m$ of the full initial set
$\DT_T=\{1,\ldots,(T+2)/2\}$ under~\eqref{eq:fold}.
All initial distances occur for legal ordinary starts, even though continued
distances may later come from absorbed starts. To compute $\DT_N$ at
$N=P+16=T+36$, put $W(X)=\sum_{j\ge0}j2^jX_j$ for binary digits $X_j$
indexed from the least significant digit.

\begin{prop}\label{prop:init}
The set $\DT_N$ consists exactly of the integers $1\le d\le 2^{37}+9$ with
\begin{equation}\label{eq:prod}
 d\equiv 2^{16}W(A)-\bigl(16B-W(B)\bigr)\pmod {2^{36}},
 \qquad 0\le A<2^{20},\quad 0\le B<2^{16}
\end{equation}
for some $A,B$. Its cardinality is $3\,149\,824\,064$.
\end{prop}
\begin{proof}
For a proposed endpoint $v_N=d$, encode the last 36 bits by
$X=\sum_{j=0}^{35}2^jb_{N-j}$. Repeated substitution gives
$2^{36}v_T=d+NX-W(X)$. Reflection permits either endpoint orientation.
If a trajectory ends at $N+2-d$, reflect its entire history. In particular
this divisibility condition is necessary for every reachable distance.
Conversely, divisibility by $2^{36}$ implies the divisibilities for each
shorter reverse prefix by reduction modulo $2^j$. Every integral predecessor
$(v_i+i b_i)/2$ is in $[1,i]$ since the numerator lies in $[1,2i+1]$.
Thus $v_T$ folds into $\DT_T$. Substituting $X=2^{16}A+B$ and
$N\equiv16\pmod{2^{36}}$ yields~\eqref{eq:prod}.

The sets of $W(A)\bmod 2^{20}$ and $16B-W(B)$ have respective sizes
$78\,856$ and $19\,972$, by the subset-sum calculation below. The first consists
of even values and the second is contained in $[0,2^{17}-18]$. Hence
distinct pairs give distinct classes, because the first terms differ
by multiples of $2^{17}$ on the residue circle. More explicitly, if two
classes coincide, the two subtracted terms must agree modulo $2^{17}$
and hence agree as integers. The two residues of $W(A)$ must then agree
modulo $2^{20}$. The smallest possible nonzero class representative is
at least $2^{17}-(2^{17}-18)=18$. The interval ends at $2\cdot2^{36}+9$ and
excludes zero, so every class, including zero, has two lifts. This gives
$2\cdot78\,856\cdot19\,972$ values.
\end{proof}

\clearpage
\section{Propagation of the complete folded set}\label{sec:sets}
The two support sizes in Proposition~\ref{prop:init} are easy to recompute.
Starting with $A_0=B_0=\{0\}$, use the following unions, reducing the first
line modulo $2^{20}$ after each addition.
\[
 \begin{aligned}
 A_{i+1}&=A_i\cup(A_i+i2^i) &&(0\le i<20),\\
 B_{j+1}&=B_j\cup(B_j+(16-j)2^j) &&(0\le j<16).
 \end{aligned}
\]
Each union introduces one independent bit. The sets $A_{20}$ and $B_{16}$
are enough to stream the initial distances directly to the first checkpoint.

\subsection{Exact storage and updates}
At an even layer $2n>T$, $d_{2n}$ is even. Put $y=d_{2n}/2$. Applying
\eqref{eq:fold} twice yields
\begin{equation}\label{eq:pair}
 u=\min(4y,\,2n+3-4y),\qquad y'=\min(u,\,n+2-u).
\end{equation}
For a checkpoint jump, take every integer $y$ in the source set, repeat
\eqref{eq:pair} with successive $n$ until the destination, and retain each
distinct result once. Equality of two states persists, so delaying
deduplication until the checkpoint preserves the exact image.

For the dense phase, let $s$ be the even destination layer. The same
backward identity over the last 24 steps gives the necessary condition
$2y+sX-W(X)\equiv0\pmod{2^{24}}$. Compute the allowed values of
$y\bmod 2^{23}$ as the subset sums of $-(s-j)2^j/2$ for $0\le j<24$,
modulo $2^{23}$. These are integral since $s$ is even. Rank the allowed
residues from zero. If their count is $L$, use the bit at position
\[
 L\lfloor y/2^{23}\rfloor+\operatorname{rank}(y\bmod 2^{23}).
\]
This index is injective. Bits are set only by propagated states, and
a missing rank triggers a failure. At $R=T+82\,844$ the program switches
to a list, with exact integer comparisons and linear probing for collisions.
The 64-bit unsigned arithmetic in~\eqref{eq:pair} has ample range,
since $y\le(n+1)/2$ throughout and the largest checkpoint is below $2^{40}$.
Only the hash address calculation deliberately uses unsigned wraparound.

\subsection{Checkpoint counts}
The recorded run in \file{fold_lift38.log} used $8\,083\,147\,592\,071$ applications
of~\eqref{eq:pair} on the main forward pass. The table lists selected cardinalities.
\begin{center}
\small
\begin{tabular}{@{}rr@{\hspace{3em}}rr@{}}
\toprule
Layer $m$ & $|\DT_m|$ & Layer $m$ & $|\DT_m|$\\
\midrule
274,877,906,960 & 3,149,824,064 & 577,364,048,638 & 4\\
274,877,989,768 & 6,628,923 & 608,231,808,384 & 4\\
311,022,909,472 & 18 & 619,986,226,720 & 4\\
353,617,531,486 & 9 & 758,029,554,638 & 2\\
429,207,571,064 & 7 & 951,290,213,722 & 1\\
\bottomrule
\end{tabular}
\end{center}
Bisection of the last interval locates the first singleton at
$S=896\,633\,800\,664$. At $S-2$ the two $y$ values are $204\,815\,374\,884$
and $92\,736\,149\,801$. Their odd-layer distances are $77\,372\,301\,129$
and $370\,944\,599\,204$. Their sum is $(S+2)/2$, so at $S$ both distances
equal $154\,744\,602\,258$. Distinct values at $S-1$ preclude any earlier
singleton. For Result~\ref{res:main}, even the later singleton at
$951\,290\,213\,722<V$ suffices.

\clearpage
\section{Recovering the last direction}\label{sec:witness}
The folded set can conceal two distinct positive residues. For example,
the two ordinary states recorded at $S$ are $154\,744\,602\,258$ and
$741\,889\,198\,408$. Their sum is $S+2$. The unit starts at $T-39$ and
$T-40$ attain these two states respectively, according to
\file{through_V3_38_image.tsv}. To identify the maximal first zero,
a single carefully chosen trajectory suffices.

\subsection{An ordinary witness}
Let $M=353\,617\,531\,486$. At layer $T$ the start $(T-33,1)$ has value
$2^{33}$, since all 33 doublings are below the corresponding moduli.
Ordinary iteration to $M$ gives $z_M=2$ in
\file{ordinary_extra38_353617531486.tsv}. The signed calculation in
\file{unit38_353617531486.tsv} gives the same value. Absorption rules out
an earlier zero.

From $(M,2)$ the scalar record \file{canonical_after_M.tsv} has the following
visits to $2$ or $0$ at even layers strictly after $M$, stopping at the first zero.
\[
 \begin{array}{c|rrrr}
 m &608\,231\,808\,384&619\,986\,226\,720&969\,355\,365\,422&2\,071\,605\,984\,630\\
 \hline
 z_m &2&2&2&0
 \end{array}
\]
To reproduce the scalar pass, store $z_{2n}=2x$, compute
$u=4x\bmod(2n+1)$ and replace $x$ by $u\bmod(n+1)$. Each reduction
requires at most one subtraction. A positive ordinary state cannot reach
zero at an odd modulus, since doubling is invertible there. In the file the
flag \texttt{Z} identifies absorption and takes precedence over the stored
restart value 2. The run stops at that flag.

\begin{proof}[Deduction of Result~\ref{res:main}]
Since $\DT_m$ is a singleton from $S$ onward, the witness at $V$ forces
$\DT_V=\{2\}$. Every start still positive at $V$ must therefore have state
$2$ or $V$, by Lemma~\ref{lem:fold}. Its ordinary state is strictly less than
$V$, so it equals $2$. All survivors now follow the witness until absorption
at $Z$. The start $(T-33,1)$ realizes the upper bound. The reduction of
Section~1 extends the conclusion to all rows through $T+1$.
\end{proof}

\subsection{Orientation checks}
An auxiliary signed implementation uses $w_i=2v_i-i-2$. With the choice
$v_i=1$ at the ambiguity in~\eqref{eq:rep}, it obeys
\[
 w_i=2w_{i-1}+
 \begin{cases}
 i,& w_{i-1}<0,\\
 -i,& w_{i-1}\ge0 .
 \end{cases}
\]
Away from $w=0$ this update commutes with reversing signs. The program
replays intervals between stored absolute values using a positive starting
sign, checks for internal centers and boundary events, and composes the signs
at the cuts. The 404 signed endpoints agree with the corresponding entries of
the 804-row scalar record. At a first zero the positive representative equals
the layer number.

In a separate check of the two directions, the last two ordinary transitions
from layer $V-2$ are
\[
 727\,016\,524\,066\longmapsto V/2\longmapsto0,\qquad
 242\,338\,841\,356\longmapsto V/2+1\longmapsto2.
\]
The signed replay in \file{verified_signed38.tsv} checks 49 branches across
11 intervals. It shares the cut locations and starting lists with the
ordinary-image computation. The upper bound above needs only the complete
folded run and the ordinary witness.

\clearpage
\section{Values of the unit-start sequence}
\subsection{A consecutive block}
For offsets $0\le j\le124$ the table \file{through_V3_38_units.tsv} records
$n=T-j$, the ordinary states at $T$, $M$ and $V$, and $D(n,1)$ and $a(n)$.
The counts grouped by absolute first-zero layer are as follows.
\begin{center}
\begin{tabular}{@{}rr@{\hspace{3em}}rr@{}}
\toprule
$D(n,1)$ & Count & $D(n,1)$ & Count\\
\midrule
274,877,906,944 & 1 & 345,064,814,766 & 4\\
275,682,647,494 & 1 & 353,617,531,486 & 25\\
280,240,980,422 & 6 & 395,822,775,832 & 1\\
290,894,474,134 & 1 & 488,142,059,966 & 6\\
301,338,787,672 & 7 & 969,355,365,422 & 45\\
321,524,705,024 & 8 & 2,071,605,984,630 & 20\\
\bottomrule
\end{tabular}
\end{center}
The counts sum to 125. All 20 starts in the final group have $z_M=2$.
The largest waiting time in this block is
$a(274\,877\,906\,801)=1\,796\,728\,077\,829$.
For a direct replication using ordinary integers, advance each unit start
to $T$ separately, then use the even-layer update of Section~\ref{sec:witness}
once the stored residue is even. Specifically, first apply~\eqref{eq:rec} twice
from $T$, since the initial state at $T$ can be odd. Record the first
absorption, checking those first two steps as well. Equal positive states at
the same layer may share the rest of their computation.

\subsection{Four larger starts}
The absorption at $Z$ ends the witness trajectory. A separate trajectory
starts at $(Z,2)$. It passes through state 2 at three later layers
\[
 H=8\,222\,637\,803\,616,\quad J=9\,242\,825\,947\,646,\quad
 K=19\,150\,097\,643\,616
\]
and first reaches zero at $Q=19\,464\,741\,184\,734$. For each of
$L=Z,H,J,K$, the unit start at $L-1$ reaches $2$ at $L$. Thus these four
terms share the indicated absolute first zero.
\begin{center}
\begin{tabular}{@{}crr@{}}
\toprule
Layer $L$ & $n=L-1$ & $a(n)=Q-n$\\
\midrule
$Z$ & 2,071,605,984,629 & 17,393,135,200,105\\
$H$ & 8,222,637,803,615 & 11,242,103,381,119\\
$J$ & 9,242,825,947,645 & 10,221,915,237,089\\
$K$ & 19,150,097,643,615 & 314,643,541,119\\
\bottomrule
\end{tabular}
\end{center}

The independent absorbing implementation in \file{ordinary_Q37.c}
replays each signed segment $[a,b]$ from the predicted starting value $x$
and also from $a+2-x$. The file \file{absolute_ordinary_Q37.tsv} contains
4,053 pairs, totaling $34\,786\,270\,400\,208$ single steps. Each row stores
$(a,x,b,z_b,z_{b-2})$. Every $z_{b-2}$ is positive. Reapplying~\eqref{eq:rec}
twice gives the recorded endpoint in every row. The complementary side
reaches zero at $H,J,K$, with a fresh start at each cut. The side from
$(Z,2)$ is continuous and positive up to its final transition at $Q$.
For example, in the unique absorbing segment on this side the stored
value at $Q-2$ is $14\,598\,555\,888\,550$. The next residue equals
$9\,732\,370\,592\,367=Q/2$, giving the asserted zero at $Q$.

These computations establish four isolated values outside the triangle.
They give no coverage of all intervening initial layers.

\clearpage
\section{Reproduction and scope}
The accompanying \file{snapshot/} was prepared for the project
repository~\cite{repo}. Locate the data directory by its file
\file{fold_lift38.log}. Identifiers G043, G041, G066 and G032 in the archived
catalogue refer respectively to the maximum, the unit table, early directions
and the later continuation.

\subsection{Short checks}
Run {\small\verb|python check_finite.py PATH|} with standard Python 3.9 or later,
where \file{PATH} is the data directory or its unique enclosing snapshot.
Keep assertions enabled. The script reads only existing files. It recomputes
the two subset-sum supports, checks the source and destination counts and
work totals of the folded pass, and verifies the last two steps at
synchronization. It also checks the 125 unit entries against the recorded
$M$-layer states, the orientation records at their common cuts, and the
final two steps in each of the 8,106 ordinary segments.

These tests detect many transcription and consistency errors. A positive
endpoint in the absorbing computation rules out an earlier zero on that
segment provided the segment was correctly advanced. Endpoint comparisons
alone cannot establish that the interior transitions were performed correctly.

\subsection{Full computation}
The following replication paths use the archived source in an isolated
working copy. The original drivers target 64-bit Windows, Python with
NumPy, and a Clang-compatible \file{leanc} from Lean 4.33.1. The compiler
path can be set with \file{LEANC}. Keep the archive unchanged. In a separate
run directory omit the stop flag \file{pause_replay.flag} and pre-existing
output or resume files for the pass being repeated.
\begin{enumerate}\raggedright
\item Run {\small\verb|python check_lifted_layer.py --check|} to compare the packed
representation against direct sets on small layers. The recorded tests
cover 352 comparisons. Running the same driver with no options uses
$(k,\ell,b,h)=(20,16,2,24)$, with $b$ the number of lifts and $h$ the
packing depth. Its C kernels are \file{fold_packed.c}, \file{fold_chunks.c}
and \file{fold_batches.c}. The final cross-check reads \file{absolute_center37.tsv}.
\item For the witness at $M$, run \file{extra_units38.py}. Keep the input
\file{canonical_continuation.tsv} for the next command.\\
{\small\verb|python canonical_after_M.py --stop 2071605984630|}\\
The scalar run and signed checks are
compared in \file{check_orientation_cuts37.py}.
\item To regenerate the signed intervals, \file{replay_signs37.py} accepts
\file{--start} and \file{--end} for the pairs $(M,Z),(Z,H),(H,J),(J,Q)$.
With the latter three interval files present, run \file{ordinary_Q37.py}
in a fresh copy without a previous \file{absolute_ordinary_Q37.tsv}.
\end{enumerate}

\noindent\textbf{Evidence and assistance.}
The large computations are reported from the project records. The short
checks are separate from a full replay. These numerical claims are outside
the Lean verification in~\cite{he}. OpenAI language models assisted with
mathematical exploration, programming, checking stored data and drafting
this paper under human direction.


\begingroup\small
\begin{thebibliography}{4}\setlength{\itemsep}{2pt}
\bibitem{dm} B. Dearden and J. Metzger, \href{https://cs.uwaterloo.ca/journals/JIS/VOL13/Dearden/dearden3.pdf}{Running modulus recursions},
\emph{J. Integer Seq.} \textbf{13} (2010), Article 10.1.6.
\bibitem{he} H. He, \emph{Strict half-entropy and sparse reachability for the binary rumor sequence (OEIS A177356)}, preprint, \href{https://doi.org/10.5281/zenodo.25295580}{doi:10.5281/zenodo.25295580}.
\bibitem{oeis} J. Metzger, \href{https://oeis.org/A177356}{A177356}, \emph{The On-Line Encyclopedia of Integer Sequences}.
\bibitem{repo} H. He, Companion repository, \url{https://github.com/HenryHe520/a177356-rumor-sequence-lean4}.
\end{thebibliography}
\endgroup
\end{document}